\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\leg}[1]{\left(\frac{#1}p\right)}
\usepackage{booktabs}
\allowdisplaybreaks[1]
\title[Square sums of central binomial transforms]{Square sums of central binomial transforms at two reciprocal parameters}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 11G20, 05A10}
\keywords{Central binomial coefficients, Cartier operator, supercongruences, Catalan numbers}
\hypersetup{pdftitle={Square sums of central binomial transforms at two reciprocal parameters},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We evaluate two square sums and their first moments modulo the square of a prime. A logarithmic differential system compares truncations under two lifts of Frobenius. A second argument using Cartier extraction extends the comparison to arbitrary truncations and all prime power depths. Together these give the two supercongruences in Z.-W.~Sun's Conjecture~18.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Write $b_j=4^{-j}\binom{2j}j$ and
\[
 U_k(d)=\sum_{j=0}^k\binom kj b_j(d-1)^j,\qquad
 V_k(d)=\sum_{j=0}^k\binom kj \frac{b_j}{j+1}(d-1)^j.
\]
The choices $d=3,1/3$ give the denominators $2^j,(-6)^j$ in the central binomial and Catalan transforms of Z.-W.~Sun \cite[Conjecture~6.7]{dual}. Put
\[
 S_N(d)=\sum_{k<N}U_k(d)^2,\qquad M_N(d)=\sum_{k<N}kU_k(d)^2.
\]
Sums start at zero. Throughout $p>3$ is prime, $\chi=\leg{-1}$ and $\eta=\leg3$.
\begin{introtheorem}\label{main}
For $r,m\ge1$, $p\nmid m$, and $d=3$ or $1/3$,
\[
 S_{p^rm}(d)\equiv\chi S_{p^{r-1}m}(d)\pmod {p^{2r}}.
\]
\end{introtheorem}
This is Sun \cite[Conjecture~18]{open} with $n=p^{r-1}m$. We first compare two solutions of a differential system, using coefficient extraction in one coordinate and integration in another. This proves the small-$m$ result. A recurrence for Laurent polynomials then gives every level for arbitrary $m$.
\begin{introcorollary}\label{dualcor}
The following congruences hold.
\begin{align*}
 S_p(3)&\equiv S_p(1/3)\equiv\chi\pmod{p^2},\\
 M_p(3)&\equiv3p\eta/4-\chi,\qquad M_p(1/3)\equiv-p\eta/4\pmod{p^2},\\
 \sum_{k<p}U_k(3)U_k(1/3)&\equiv\eta\pmod p,\\
 \sum_{k<p}V_k(3)^2&\equiv4\chi-6\eta+3\pmod p,\\
 \sum_{k<p}V_k(1/3)^2&\equiv4\chi+2\eta-5\pmod p.
\end{align*}
\end{introcorollary}
These are precisely both parts of \cite[Conjecture~6.7]{dual}.

Theorem~\ref{main} follows from the small multipliers in \hyperref[small]{Section~\ref*{small}} and the extension in \hyperref[arb]{Section~\ref*{arb}}. The last section proves Corollary~\ref{dualcor}, using the case $m=r=1$ of Theorem~\ref{main} for its first line. We count this common case only once when comparing the two questions.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\footnotesize,align=center,draw=citeblue!65,rounded corners,inner sep=4pt},>=Stealth]
\node (a) at (0,0) {Differential system\\Section 2};
\node (b) at (3.35,0) {Two lifts\\Sections 3 and 4};
\node (c) at (6.75,0) {Small multipliers\\Section 5};
\node (d) at (10.2,0) {Cartier induction\\Section 6};
\node (e) at (10.2,-1.25) {Theorem A};
\node (f) at (6.75,-1.25) {Corollary B};
\draw[->] (a)--(b);\draw[->](b)--(c);\draw[->](c)--(d);\draw[->](d)--(e);\draw[->](e)--(f);
\end{tikzpicture}
\end{center}
\section{A differential system}
Summing the defining binomial transform gives
\[
 \sum U_k(d)z^k=((1-z)(1-dz))^{-1/2},\qquad
 U_k(d)=\sum_{j=0}^k b_jb_{k-j}d^j.
\]
Logarithmic differentiation of the generating function gives
\begin{align}
 (k+1)U_{k+1}&=(k+1/2)(1+d)U_k-kdU_{k-1},\label{rec}\\
 (d-1)\partial_d U_k&=k(U_k-U_{k-1}).\nonumber
\end{align}
Here $U_{-1}=0$. Multiplying \eqref{rec} by $U_k$ and summing up to $N-1$ gives
\[
 (1+d)\sum_{k<N}kU_kU_{k-1}+NU_NU_{N-1}
 =(1+d)(M_N+S_N/2).
\]
Consequently $\partial_d((d-1)S_N)=2NU_NU_{N-1}/(1+d)$.
Put $d=-t^2$, $w=(1-t)/(1+t)$ and define
\[
 Y_N(t)=\binom{A_N}{B_N}=\binom{U_N(-t^2)}{tU_{N-1}(-t^2)},\qquad
 P_N(t)=(1+t^2)S_N(-t^2).
\]
Substitution, eliminating $U_{N-2}$ by \eqref{rec}, yields
\begin{equation}\label{sys}
 dY_N=N\Omega Y_N,\qquad
 \Omega=\frac{2}{1+t^2}\begin{pmatrix}t&-1\\-1&1/t\end{pmatrix}dt,\qquad
 dP_N=-2NA_NB_N\,dw/w .
\end{equation}
The letter $d$ before a function now denotes a differential.

\section{Extraction at multiples of the prime}
Set $N=pn=p^rm$, $h=(p-1)/2$, $\lambda=4^{-(p-1)n}$,
$D=\operatorname{diag}(1,\chi)$ and $\Lambda=\operatorname{diag}(\lambda,\chi/\lambda)$.
In particular $\Lambda\equiv D\bmod p^r$. Write $C_t\sum a_jt^j=\sum a_{pj}t^j$.
\begin{lemma}\label{extract}
$C_tY_N\equiv\Lambda Y_n\bmod p^{2r}$.
\end{lemma}
\begin{proof}
For nonnegative integers $x$, write $R(x)=b_{px}/b_x$. Separating multiples of $p$ in the factorials gives
\[
 R(x)=4^{-(p-1)x}\exp F(x),\qquad
 F(x)=L(2x)-2L(x),\quad
 L(x)=\sum_{j=0}^{x-1}\log\prod_{a=1}^{p-1}(1+pj/a).
\]
The logarithm is the $p$-adic series at $1$. The $k$th term after expansion is
\[
 \frac{(-1)^{k+1}p^k}k\left(\sum_{a=1}^{p-1}a^{-k}\right)\sum_{j<x}j^k.
\]
The power sum polynomial has denominators dividing $\operatorname{lcm}(1,\ldots,k+1)$ by expanding in falling factorials and summing. The harmonic factors for $k=2,1$ are divisible by $p,p^2$, respectively, by summation in $\Fp^\times$ and pairing $a,p-a$. For $k\ge3$,
$k-v_p(k)-\lfloor\log_p(k+1)\rfloor\ge3$ and tends to infinity. Thus $L$ is a restricted power series with coefficients in $p^3\Zp$. The product inside the logarithm is invariant under $j\mapsto-1-j$. Extending finite sums to negative upper bounds by the polynomial difference identity gives $L(-x)=-L(x)$. Hence $F$ is odd with zero linear term.

We also need the shifted identity
\begin{equation}\label{shift}
 b_{px+h}/b_x=\chi/R(x+1/2),
\end{equation}
where $R$ is extended continuously using the preceding series. To check it define
$\Gamma(a)=(-1)^a\prod_{1\le j<a,\ p\nmid j}j$ for positive integers. This extends continuously to $\Zp$, since the unit residues in any block of length $p^s$ have product $-1$ modulo $p^s$ by pairing inverses. The ratio $\Gamma(y+1)/\Gamma(y)$ equals $-y$ on units and $-1$ otherwise. Thus $\Gamma(y)\Gamma(1-y)=(-1)^{a(y)}$ for the least positive residue $a(y)$ modulo $p$, by starting at $1$ and using the ratio and continuity. Separating unit factors in $b_x=(1/2)_x/x!$ gives
\[
 R(x)=\frac{\Gamma(1/2+px)\Gamma(1)}{\Gamma(1+px)\Gamma(1/2)},\qquad
 \frac{b_{px+h}}{b_x}=\frac{\Gamma(p(x+1/2))\Gamma(1)}
 {\Gamma(1/2+p(x+1/2))\Gamma(1/2)} .
\]
The first equality extends by continuity. Multiplying the second by $R(x+1/2)$ proves \eqref{shift}.

In $A_N$ the retained terms have indices $pj$ and $p(n-j)$ in the convolution. In $B_N$ the two indices are $pj+h$ and $p(n-1-j)+h$, with sign $(-1)^{pj+h}=\chi(-1)^j$. Put $x=j$ in the first case, $x=j+1/2$ in the second, and $y=n-x$. By the formulas above the corresponding coefficient of $\Lambda Y_n$ is multiplied by $\exp(\pm(F(x)+F(y)))$. Put $s=\min(v_p(x),r-1)$. Each odd power of degree at least three in the sum factors by $x+y$ with remaining degree at least two. Hence
\[
 v_p(F(x)+F(y))\ge 3+r-1+2s.
\]
The coefficient of $t^{2x}$ in $Y_n$ has valuation at least $r-1-s$, since $tY'_n=n(t\Omega/dt)Y_n$ has integral series after division by $n$. Adding these bounds proves the lemma.
\end{proof}

\section{Changing the lift}
We use the Gauss valuation (minimum coefficient valuation for polynomials, extended to quotients and the completion), adjoining $i^2=-1$ if needed. Set
\[
 u=\frac{1-w^p}{1+w^p}
 =\frac{(1+t)^p-(1-t)^p}{(1+t)^p+(1-t)^p}.
\]
For $v=t^p$ or $u$, put $f=1+t^2$, $g=t^2/f$, $q=(1+it)/(1-it)$ and define the symmetric matrix $H(t,v)$ by
\[
 H_{11}=p^{-1}\log\frac{f(t)^p}{f(v)},\quad
 H_{22}=p^{-1}\log\frac{g(t)^p}{g(v)},\quad
 H_{12}=ip^{-1}\log\frac{q(t)^p}{q(v)^\chi}.
\]
All arguments reduce to $1$ because $i^p=\chi i$, so $H$ is integral. The differential of $H$ equals $\Omega(t)-D\Omega(v)D/p$ with pullback understood.
\begin{lemma}\label{change}
For both lifts,
\[
 Y_N(t)\equiv(\Lambda+NH(t,v)D)Y_n(v)\pmod {p^{2r}}.
\]
\end{lemma}
\begin{proof}
First take $v=t^p$. As series at zero, $C_tH=0$ by the elementary logarithm expansions (in the second diagonal entry the powers of $t$ cancel). Thus Lemma~\ref{extract} proves the congruence on exponents divisible by $p$. On the remaining exponents it holds first modulo $p^r$ by \eqref{sys}. Apply $t\partial_t$ to the proposed equality. On its right the derivative of $Y_n(t^p)$ contributes $ND(v\Omega(v)/dv)Y_n(v)$ modulo $p^{2r}$, cancelling the negative part of the derivative of $NH D$. The other part agrees with the left derivative by the congruence modulo $p^r$. Division by exponents prime to $p$ proves the assertion. The series calculation implies the Gauss congruence since all denominators after truncating the logarithms have unit constant coefficient and integral coefficients, with integral logarithm tails tending to zero.

Now $t^p-u$ has valuation at least one. The Taylor expansion about $u$ of the system \eqref{sys} gives
\[
 Y_n(t^p)\equiv\left(I+n\int_u^{t^p}\Omega\right)Y_n(u)\pmod {p^{2r}}.
\]
Indeed the Taylor coefficients of the entries of $\Omega/dt$ at $u$ are integral. In the $j$-fold iterated integral a term of degree $\ell\ge j$ has distinct integration denominators among $1,\ldots,\ell$. Its valuation including $n^j$ is at least $j(r-1)+\ell-v_p(\ell!)$. For $j\ge2$ this is at least $2r$. The single integral with its factor $n$ lies in $p^r$. Finally
$H(t,u)-H(t,t^p)=D(\int_u^{t^p}\Omega)D/p$
by the local logarithm series. Substitution gives the result.
\end{proof}

\section{Integration in the second coordinate}\label{small}
\begin{proof}[Proof of Theorem~\ref{main} for $2m<p$]
Expand Lemma~\ref{change} for $v=u$ at $w=0$. All rational denominators in the logarithm arguments are units there modulo $p$. In this coordinate
\[
 f=\frac{2(1+w^2)}{(1+w)^2},\qquad
 g=\frac{(1-w)^2}{2(1+w^2)},\qquad q=i\frac{1-iw}{1+iw}.
\]
Consequently $C_wH$ is a constant diagonal matrix of trace zero. Indeed each nonconstant logarithm is a linear combination of
\[
 \frac1p\log\frac{(1-\alpha w)^p}{1-\alpha^p w^p},
 \qquad \alpha\in\{1,-1,i,-i\},
\]
which have no terms of degree divisible by $p$. The diagonal constants are opposite, and $i^p/i^\chi=1$.
In the product of the two coordinates of $Y_N$, terms quadratic in $NH$ vanish modulo $p^{2r}$. The constant diagonal corrections cancel there since $\Lambda\equiv D\bmod p^r$. The other terms linear in $NH$ have no exponents divisible by $p$, since $Y_n(u)$ is a series in $w^p$. Therefore
\[
 R_*=A_NB_N-\chi A_n(u)B_n(u)\in p^r\Zp[[w]],\qquad
 C_w R_*\in p^{2r}\Zp[[w]].
\]
For $E=P_N(t)-\chi P_n(u)$ we have $w\partial_w E=-2NR_*$ by \eqref{sys}. Thus modulo $p^{2r}$ only powers of $w^{p^{r+1}}$ occur in $E$. Indeed coefficients of degree prime to $p$ vanish, and for degrees of valuation between $1$ and $r$ division loses at most $r$ digits from $3r$.

On the other hand $E$ is congruent modulo $p^{2r}$ to an even polynomial in $t$ of degree bounded by
\[
 \max\{4N-2,(4n-2)p+(2r-1)(p-1)\}<2p^{r+1}.
\]
To see this, divide numerator and denominator of $u$ by $2$ and expand inverse powers of the denominator $1+pB(t)$ to order $2r-1$, with $\deg B\le p-1$. The inequality follows from $2m\le p-1$ and $2r-3<2p^{r-1}$.

If that polynomial has a nonzero digit, divide by its minimum coefficient power of $p$ and reduce modulo $p$. The resulting even polynomial has series in $w^{p^{r+1}}$ only. It lies in $\Fp(t^{p^{r+1}})$, since vanishing of the derivative puts a rational function in $\Fp(w^p)$, and one repeats in $w^p$ and successive powers. Every polynomial in this field has only exponents divisible by $p^{r+1}$. Evenness and the degree bound force a constant. But $t=i$ gives $w=-i$, $u=\chi i$, so $E=0$ there, contradicting a nonzero constant. This proves $E\equiv0$.

For $t^2=-3,-1/3$ respectively, $w+w^{-1}=-1,1$. These are third and sixth roots of unity, so $u=\pm t$. The denominators and $1+t^2$ are units for $p>3$. Dividing by $1+t^2$ gives the result.
\end{proof}

\section{Cartier extraction for arbitrary truncations}\label{arb}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix $d=3$ or $1/3$. Put $a=(1+d)/2$, $c=(d-1)/4$, $T(X)=a+c(X+X^{-1})$ and $F=T(X)T(Y)$. Constant term extraction gives $\operatorname{CT} T^k=U_k(d)$, since $T=1+c(1+X)(1+X^{-1})$. Thus $\operatorname{CT} F^k=U_k^2$. Write $F_q=F(X^q,Y^q)$,
$G_q(Z)=\sum_{k<q}Z^k$ and let $C_q$ retain exponents in both variables divisible by $q$ and divide them by $q$. For $q=p^r$, $r\ge0$, define the Laurent polynomials
\[
 B_{r,j}=C_q\left(G_q(F)(F^q-F_q)^j\right)\qquad (j\ge0).
\]
In particular $B_{0,j}=[j=0]$. Every $B_{r,j}$ is supported in $[-j,j]^2$ since each exponent before extraction has magnitude at most $q-1+qj$. These polynomials are invariant under either inversion and interchange. For $r\ge1$ put
$D_{r,j}=B_{r,j}-\chi B_{r-1,j}$.
We prove
\begin{equation}\label{D}
 D_{r,j}\equiv0\pmod {p^{2r+\max(0,j-2)}}.
\end{equation}
Indeed, this suffices for the theorem, because for any $m\ge1$,
\begin{equation}\label{apply}
 S_{p^rm}-\chi S_{p^{r-1}m}
 =\operatorname{CT}\sum_{j\ge0} D_{r,j}[Z^j]G_m(F+Z).
\end{equation}
This follows by writing $G_{qm}(F)=G_q(F)G_m(F^q)$, expanding around $F_q$, and applying $C_q$ before taking constant terms. In particular $D_{r,0}=S_{p^r}-\chi S_{p^{r-1}}$ is a scalar divisible by $p^{2r}$ by the preceding section. Since $m=2$ also satisfies $2m<p$ for every prime under consideration, \eqref{apply} yields
\begin{equation}\label{probe}
 \operatorname{CT} D_{r,1}\equiv0\pmod {p^{2r}}\quad(r\ge1).
\end{equation}

Set $G=G_p$ and introduce
\[
 L_{kj}=[Z^j]G(F+Z)\big((F+Z)^p-F_p\big)^k .
\]
Using $G_{pq}(F)=G_q(F)G_p(F^q)$, first applying $C_q$ and then $C_p$, gives
\[
 B_{r+1,k}=C_p\sum_j B_{r,j}L_{kj},
 \qquad D_{r+1,k}=C_p\sum_j D_{r,j}L_{kj}.
\]
The latter identity holds for $r\ge1$ by subtraction. In each factor $(F+Z)^p-F_p$ all coefficients except that of $Z^p$ are divisible by $p$. Thus
\[
 v_p(L_{kj})\ge\max(0,k-\lfloor j/p\rfloor).
\]
It follows by induction that when passing from level $r-1$ to $r$ with $r\ge2$, \eqref{D} at the preceding level implies
\[
 v_p(D_{r,k})\ge2r-2+k \qquad(k\ge1),
\]
because $\max(0,j-2)\ge\lfloor j/p\rfloor$ for every $j$. At $r=1$ the same estimate follows directly from $F^p-F_p\equiv0\bmod p$. Thus at each step we only have to gain one digit for $D_{r,1}$, and all the bounds for $j\ge2$ are already available.

For $p\ge11$, the preceding section applies to $m=1,2,3,4$. Subtracting \eqref{apply} at consecutive values gives
\[
 \operatorname{CT}(D_{r,1} F^\ell)\equiv0\pmod {p^{2r}},
 \qquad \ell=0,1,2,
\]
after division by $\ell+1$. Write $D_{r,1}=p^{2r-1}K$ and $k_{ab}=[X^aY^b]K$. The support and symmetries leave only $k_{00},k_{10},k_{11}$ independent. Dividing by $U_\ell^2$, a unit here, shows that
\[
 k_{00}+4k_{10}z+4k_{11}z^2
\]
vanishes modulo $p$ at $z=([X]T^\ell)/U_\ell=0,\epsilon/4,4\epsilon/9$ with $\epsilon=1,-1$ for $d=3,1/3$, respectively. The values are distinct, so $K\equiv0\bmod p$.

For $p=5,7$ we again put $D_{r,1}=p^{2r-1}K$. In addition to $\operatorname{CT}K\equiv0\bmod p$, we have
\[
 \operatorname{CT}(G'(F)K)\equiv
 \operatorname{CT}\big((L_{11}/p)K\big)\equiv0\pmod p.
\]
For the first assertion take constant terms in the recurrence for $D_{r+1,0}$ modulo $p^{2r}$. Only $j=1$ can contribute, and $L_{01}=G'(F)$. For the second use \eqref{probe} at $r+1$ and the recurrence for $D_{r+1,1}$ modulo $p^{2r+1}$. The term $j=0$ has valuation at least $2r+1$, as do those with $2\le j<p$ since $p\mid L_{1j}$. For $j\ge p$ use $2r+j-2\ge2r+1$. These applications at $r+1$ use only the two independently proved cases $m=1,2$.

For clarity the rows of the last two linear forms on $(k_{00},k_{10},k_{11})$ and the determinant after prefixing $(1,0,0)$ are
\[
 \begin{array}{cc|ccc}
 p&d&G'(F)&L_{11}/p&\det\\\hline
 5&3&(0,3,4)&(4,4,3)&3\\
 5&1/3&(1,2,2)&(1,2,3)&2\\
 7&3&(0,2,3)&(1,2,6)&6\\
 7&1/3&(6,5,1)&(2,6,2)&4
 \end{array}
\]
The entries can be obtained by multiplying the central, axial and diagonal coefficients by $1,4,4$ respectively, using
$L_{11}/p=G'(F)(F^p-F_p)/p+G(F)F^{p-1}$.
For example, for $F^\ell$ the three coefficients are $u_\ell(0)^2$, $u_\ell(0)u_\ell(1)$ and $u_\ell(1)^2$, where $u_0(s)=[s=0]$ and $u_{\ell+1}(s)=au_\ell(s)+c(u_\ell(s-1)+u_\ell(s+1))$. The table is nonsingular in each case, so $K\equiv0\bmod p$. This completes the induction and the proof.
\end{proof}

\section{First moments and Catalan transforms}
\begin{proof}[Proof of Corollary~\ref{dualcor}]
The unweighted squares follow by taking $r=m=1$. For the moments the exact identity is
\begin{align*}
 &(3d-1)(d-1) S_N+4(d-1)^2 M_N\\
 &\qquad=4N^2(U_N-dU_{N-1})^2+
 \frac{4Nd(d-1)}{d+1}U_NU_{N-1}.
\end{align*}
Indeed, substitute $(N+1)U_{N+1}=(N+1/2)(1+d)U_N-NdU_{N-1}$ into the right side at $N+1$. Subtraction of its value at $N$ cancels the $U_{N-1}^2$ and mixed terms and leaves $(d-1)(3d-1+4N(d-1))U_N^2$. Both sides vanish at zero. The binomial transform gives $U_p\equiv(1+d)/2$ and $U_{p-1}\equiv d^h\bmod p$, using $b_p\equiv1/2$ and $b_j\equiv(-1)^j\binom hj$ for $j<p$. Substitution proves both moment assertions.

For $k<p$ the polynomial $Q_d(k)=\sum_{j\le h}\binom kj b_j(d-1)^j$ represents $U_k(d)$ modulo $p$. Only degree $2h=p-1$ contributes to the sum of a product of two such polynomials. Its contribution is the negative of the product of their leading coefficients. Since $(h!)^2\equiv-\chi$ and $b_h^2\equiv1$, the sum for parameters $d,e$ equals $\chi((d-1)(e-1))^h$ modulo $p$. At $3,1/3$ this is $\eta$.

Write $x=(d-1)/4$. Pascal's rule and the ratio of consecutive central binomial coefficients give $2xV_k=dU_k-U_{k+1}$. Replacing $U$ by $Q$ gives a polynomial with twice the leading coefficient of $Q_d$, hence squared sum $4\chi$. It represents $V_k$ except at $p-1$, where its value is $V_{p-1}+1$ modulo $p$ since $Q_d(p)=1\bmod p$. Correcting that term gives
\[
 \sum_{k<p}V_k^2\equiv4\chi-2V_{p-1}-1
 \equiv4\chi+(1+x)/x-d^{h+1}/x\pmod p.
\]
The two substitutions complete the proof.
\end{proof}

\section*{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R3}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The accompanying Python file \texttt{verify\_transforms.py} uses integer arithmetic to reproduce the finite table and test the statements independently. Run \texttt{python3 verify\_transforms.py} with assertions enabled. The program checks all seven displays at 24 primes and 610 prime-power cases. Only the four finite rows at 5 and 7 enter the proof. The proofs use no numerical extrapolation.

\section*{Disclosure}
OpenAI ChatGPT and Codex assisted with derivations, drafting and computational checks. This research manuscript is a proposed proof for independent review.

\end{document}